\documentclass[12pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{geometry}
\usepackage{booktabs,makecell}
\numberwithin{equation}{section}
\usepackage{hyperref}
\usepackage{graphicx}
\usepackage{float}
\usepackage[compatible]{algpseudocode}
\usepackage{caption}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{conjecture}[theorem]{Conjecture}

\title{FR (Function‑of‑R) Decoupling‑by‑Bisection Framework: Discrete Dynamical Analysis of the Collatz Map}
\author{Fei Ren\thanks{Corresponding author , Bureau of Culture and Tourism of Yuecheng District,Shaoxing city,China, hust\_renfei@alumni.hust.edu.cn} 
\qquad Fuwen Ren \thanks{Originator of the FR Decoupling‑by‑Bisection idea and author of the Lean formalization, Shaoxing Yangming High School,China, 1725806682@qq.com}}
\date{\today}

\begin{document}

\maketitle

\begin{abstract}
The analysis of state evolution for discrete dynamical systems is a fundamental problem in discrete mathematics and dynamical systems. This paper introduces the \textbf{FR (Function‑of‑R) Decoupling‑by‑Bisection Framework} (hereafter abbreviated as the FR Framework) and investigates novel phase‑space representations for discrete iterative maps, using the Collatz map as a concrete example.

We decompose every initial positive odd integer as $n_0 = 2Q + R$, with $Q\ge 0$ and $R=1$. The large‑magnitude component $2Q$ is separated from the residual component $R$. Under this decomposition, $2Q$ evolves under pure scaling operations, while $R$ governs the “multiply‑by‑three‑plus‑one without carry propagation” rule and absorbs modulo‑2 factors generated during division‑by‑two steps. This mechanism prevents perturbations from the “$+1$” operation from contaminating the large‑magnitude component, transforming the original Collatz iteration into a deterministic dynamical system defined on two‑dimensional pairs $(Q,R)$.

For a long time, researchers have sought a globally monotone Lyapunov potential for the Collatz map. Under the assumptions that the orbit is bounded and \(Q>0\), the FR Framework introduces the basic FR function \(x=Q/R\), which is proved to be non-increasing. The framework further constructs the strengthened FR potential $y$, and rigorously proves that $y$ is a globally decreasing, well-ordered integer-valued Lyapunov potential satisfying \(y_{t+1}\le y_t-1\). This provides a new Lyapunov-type tool for studying nontrivial cycles.In particular, we prove that no nontrivial FR cycle can occur in the FR binary state space when \(Q>0\). Therefore, any nontrivial Collatz cycle, if it exists, must first reach the case \(Q=0\).

For the regime \(Q=0\), we introduce the phase-transition function \(z=\frac{R}{(Q-R)^2},\)to describe the local geometry near crossing points.We then formulate the concavity conjecture (Conjecture 6.10): every first crossing satisfies \(R_{tc}\le 14\). The crossing state has the form \((R_{tc}-1,R_{tc})\), so the corresponding Collatz value is
\[
n_{tc}=2Q_{tc}+R_{tc}=3R_{tc}-2\le 40.
\]
The finite verification that every \(n\le 40\) converges to the trivial cycle \(1\to4\to2\to1\) shows that the orbit after the crossing enters this cycle.

The limit-truncation conjecture (Conjecture 8.3) ensures that the orbit reaches \(Q=0\) in finitely many steps. However, arrival at \(Q=0\) alone does not bound the subsequent evolution of R. The concavity conjecture supplies the required constraint on R at the first crossing. Therefore, under the joint assumptions of the Conjecture 6.10 and Conjecture 8.3, divergent orbits are excluded. Both conjectures remain open.

We perform exhaustive searches over all odd integers satisfying $5\le n\le 10^{11}$. Only four distinct first‑crossing configurations appear: $(1,2)$, $(3,4)$, $(4,5)$, and $(13,14)$, showing clear structural regularity and strong convergence tendencies. These numerical observations provide empirical evidence for the concavity condition $\Delta_2\le 0$ and the bound $R\le 14$, though they do \textbf{not} prove the statement for all integers.

It is emphasised that this paper does \textbf{not} establish a proof of the Collatz conjecture. In particular, the exclusion of divergent orbits is conditional on both the concavity conjecture and the limit-truncation conjecture.

The core contribution of this work is the FR decoupling framework together with a set of mathematical tools, including the FR basic function $x$,the FR Lyapunov potential function $y$, the discrete rate‑of‑change $V$, and the FR phase‑transition function $z$. These tools allow us to decompose the originally chaotic iteration into a transparent structural representation. They may offer new viewpoints for the study of discrete chaos, including carry‑propagation analysis for pseudo‑random number generators (PRNGs), discrete state automata, and cryptanalysis.

\end{abstract}
\textbf{Keywords}: discrete dynamical systems; Collatz map; FR (Function‑of‑R) Decoupling‑by‑Bisection Framework; monotonic potential function; phase-transition boundary

\section{Introduction}
Piecewise‑linear discrete dynamical systems are widely studied within discrete dynamics. Representative examples include the tent map, the Bernoulli shift map, and the Lozi map~\cite{yu2019survey}. A well‑known benchmark problem is the Collatz map: for an odd integer $n$, apply $n\mapsto 3n+1$; for an even integer $n$, apply $n\mapsto n/2$. The Collatz conjecture asserts that every positive integer eventually reaches the trivial cyclic orbit $1\to 4\to 2\to 1$~\cite{lagarias1985}.

Decades of research have approached the Collatz problem from number‑theoretic, probabilistic, and computational perspectives. Notable directions include encoding iterations as binary sequences via parity vectors~\cite{Terras1976}, probabilistic arguments establishing that almost all orbits are logarithmically bounded~\cite{Tao2022}, orbit reduction and residue‑class partitioning~\cite{ren2023partition}, and computational exhaustive searches that rule out cycles of certain lengths~\cite{Steiner1977,Simons2005}.

The problem remains unresolved. A central difficulty stems from the tight coupling between multiplicative scaling ($\times 3$, $\div 2$) and additive carry propagation ($+1$), which gives rise to chaotic behaviour. Conventional analytical techniques struggle with this coupling, and structured tools for analysing its two‑dimensional state space are largely absent~\cite{lagarias2012}. Reduced‑form dynamical analysis and large‑scale numerical exploration serve as important approaches for understanding Collatz iteration behaviour. In‑depth investigations into the periodic features and empirical statistical properties of reduced Collatz dynamics have been carried out~\cite{ren2025reduced,ren2019reduceddata}.

This paper introduces the \textbf{FR (Function‑of‑R) Decoupling‑by‑Bisection Framework}. Using the decomposition $n=2Q+R$ with initial condition $R=1$, we construct two‑dimensional states $(Q,R)$. The large‑magnitude term $2Q$ is isolated, evolving only under pure scaling, while $R$ absorbs all carry disturbances and insulates $2Q$ from perturbations induced by “$+1$”. Making use of the associated basic potential function $x=Q/R$, we establish a rigorous result: non‑trivial periodic orbits cannot occur within states where $Q>0$.

Within this framework, we define crossing points and the phase‑transition function $z$, from which the concavity conjecture is proposed: every first crossing satisfies $R_{tc}\le 14$. Conditional on the validity of the concavity conjecture, non‑trivial cycles in the $Q=0$ regime can be reduced. Even so, the concavity conjecture and divergent‑orbit scenarios remain open research problems.

Large‑scale numerical scanning over the range $5\le n\le 10^{11}$ yields exactly four types of first‑crossing configurations: $(1,2)$, $(3,4)$, $(4,5)$, and $(13,14)$. These observations provide structural numerical evidence for the concavity condition $\Delta_2\le 0$.

We stress explicitly that this paper does not provide a complete proof of the Collatz conjecture. The FR Framework is presented as a new toolset that reorganizes the original Collatz dynamics into a more tractable structured formulation.

The analysis separates two open problems. The possible existence of non-trivial cycles in the \(Q=0\) regime is constrained by the concavity conjecture. For divergent orbits, the argument requires both the concavity conjecture and the limit-truncation conjecture. The latter ensures that the orbit reaches \(Q=0\) in finitely many steps. However, arrival at \(Q=0\) alone does not bound the subsequent evolution of R. The concavity conjecture supplies the required constraint on R at the first crossing, namely \(R_{tc}\le 14\), which gives \(n_{tc}\le 40\). Since every integer at most 40 converges to the trivial cycle \(1\to4\to2\to1\), the post-crossing orbit enters that cycle.

This framework may also be generalized to broader families of discrete chaotic systems.
\section{Design Principles of the FR Bisection Algebraic Formulation}
\subsection{From Binary Bits to an Extended Low‑Order Component}
In standard binary representation, any integer $n$ can be written as $n=2Q+R$, where $R\in\{0,1\}$ denotes the least‑significant bit (LSB), and $Q=\lfloor n/2\rfloor$ denotes the higher‑order component.

Within Collatz dynamics, multiplication‑by‑three and addition‑by‑one generate complicated carry chains. Restricting $R$ strictly to a single binary bit ($R\in\{0,1\}$) enforces tight coupling between parity evaluation and scaling arithmetic:
\begin{enumerate}
\item Iteration rules switch between $3n+1$ and $n/2$ according to parity;
\item Carry propagation originating from addition contaminates the higher‑order term $Q$, creating long dependent chains that complicate analytical treatment.
\end{enumerate}

The core conceptual step of this work modifies the standard binary decomposition: we relax the constraint on the low‑order component $R$, lifting it from a single binary bit into an \textbf{ extended low‑order component}, so that $R\in\mathbb{Z}_{>0}$.

This transformation achieves three layers of decoupling:
\begin{itemize}
\item \textbf{Parity decoupling}: since $2Q$ is always even, the parity of $n$ is determined entirely by $R$.
\item \textbf{Carry decoupling}: all additive disturbances ($+1$) and division‑derived remainders $\epsilon = Q \bmod 2$ are confined inside the low‑order component $R$. This component absorbs every $0/1$ factor released by right‑shift operations applied to $Q$.
\item \textbf{Lossless exactness}: the identity $n_{t+1}=2Q_{t+1}+R_{t+1}$ holds strictly at every iteration, with no truncation or rounding error whatsoever.
\end{itemize}

\subsection{Structural Features of the Dynamical Partition}
Based on the decomposition $n=2Q+R$, the dynamical state space is partitioned into two logical sub-components:
\begin{enumerate}
\item \textbf{Higher‑order pure‑scaling component $Q$}
\begin{itemize}
\item $Q$ is updated only via multiplication‑by‑three or floor‑division‑by‑two.
\item Odd‑step update: $Q\leftarrow 3Q$; no additive disturbances arise, so carry‑chain effects are isolated.
\item Even‑step update: $Q\leftarrow \lfloor Q/2\rfloor$, corresponding to a pure right shift. All $0/1$ factors released are absorbed by $R$.
\end{itemize}
\item \textbf{Low‑order perturbation‑carrying component $R$}
\begin{itemize}
\item $R$ absorbs all nonlinear disturbances and carry information: on odd steps $R\leftarrow 3R+1$; on even steps $R\leftarrow R/2+\epsilon$, where $\epsilon = Q\bmod 2$ is the factor released from $Q$.
\item The parity of $R$ determines the subsequent iteration branch.
\item No carry is ever propagated from $R$ back into $Q$, eliminating cross-component carry propagation.
\end{itemize}
\end{enumerate}

\section{Fundamental Definitions and State‑Transition Rules}
\subsection{State Representation for the FR Decoupling‑by‑Bisection Framework}
\begin{definition}[State Representation]
For any positive integer $n$, if
\begin{equation}
n = 2Q + R,
\end{equation}
with $Q\in\mathbb{Z}_{\ge 0}$ and $R\in\mathbb{Z}_{>0}$, then the ordered pair $(Q,R)$ is termed an \textit{FR state} of $n$.

Given an initial odd integer $n_0$, we impose the odd‑normalisation initial condition:
\begin{equation}
Q = \frac{n_0-1}{2},\qquad R = 1.
\end{equation}
\end{definition}

\begin{remark}
For a fixed positive integer $n$, the static decomposition $n=2Q+R$ with $Q\ge 0, R>0$ admits infinitely many pairs $(Q,R)$. Within the iterative framework of this paper, however, we fix the initial condition $R_0=1$. Combined with the state-transition rules below, this uniquely determines the orbit sequence $(Q_t,R_t)$ for all subsequent steps.
\end{remark}

\begin{definition}[State‑Transition Rules]
Given a current FR state $(Q,R)$, the next state $(Q',R')$ is defined piecewise:
\begin{itemize}
\item If $R$ is odd (carry-propagation case):
\begin{equation}
Q' = 3Q,\qquad R' = 3R + 1.
\end{equation}
\item If $R$ is even (scaling case):
\begin{equation}
Q' = \left\lfloor \frac{Q}{2} \right\rfloor,\qquad
R' = \left\lfloor \frac{R}{2} \right\rfloor + (Q \bmod 2).
\end{equation}
\end{itemize}
\end{definition}

\begin{theorem}[Equivalence with the Collatz Map]
The above update rules are exactly equivalent to the Collatz iteration. Precisely, suppose \(n=2Q+R\). After one iteration step, writing \(n'=2Q'+R'\), we have
\begin{equation}
n'=T(n)=
\begin{cases}
3n+1, & n \text{ is odd},\\
n/2, & n \text{ is even}.
\end{cases}
\end{equation}
\end{theorem}

\begin{proof}
We treat the two parity cases separately.

\medskip
\noindent\textbf{Case 1: \(R\) is odd.}
Here \(n=2Q+R\) is odd, so \(T(n)=3n+1\). Compute
\[
3n+1 = 3(2Q+R)+1 = 6Q+3R+1 = 2(3Q)+(3R+1).
\]
Set \(Q'=3Q\), \(R'=3R+1\). Then
\[
n'=2Q'+R' = 6Q+3R+1 = 3n+1 = T(n).
\]

\medskip
\noindent\textbf{Case 2: \(R\) is even.}
Here \(n=2Q+R\) is even, so \(T(n)=n/2\). Compute
\[
\frac{n}{2}=\frac{2Q+R}{2}=Q+\frac{R}{2}.
\]
Write \(Q=2q+\varepsilon\), with \(\varepsilon = Q\bmod 2\in\{0,1\}\). Then
\[
Q+\frac{R}{2}=2q+\varepsilon+\frac{R}{2}=2q+\left(\varepsilon+\frac{R}{2}\right).
\]
Assign
\[
Q'=\left\lfloor \frac{Q}{2}\right\rfloor = q,\qquad
R'=\frac{R}{2}+\varepsilon.
\]
It follows that
\[
n'=2Q'+R' = 2q+\frac{R}{2}+\varepsilon = Q+\frac{R}{2} = \frac{n}{2}=T(n).
\]

Since \(Q\) evolves only via multiplication‑by‑three and floor‑division‑by‑two, we always maintain \(Q\ge 0\).
Starting from \(R=1\), \(R\) is updated only by \(3R+1\), division‑by‑two, and addition of \(\varepsilon\). Consequently \(R>0\) persists for all iterations: in case one, \(R'=3R+1>0\); in case two, \(R'=R/2+\varepsilon \ge 1>0\).

Therefore the FR state‑transition rules are strictly equivalent to the original Collatz map. Appendix A demonstrates the iteration sequence for the example initial value \(n=7\).
\end{proof}

\begin{definition}[Iteration‑step Classification]
Within iteration trajectories, we classify steps according to the parity of \(R\) and \(Q\):
\begin{itemize}
\item Odd step: \(R\) is odd.
\item Odd‑even step: \(R\) even, \(Q\) odd.
\item Even‑even step: \(R\) even, \(Q\) even.
\end{itemize}
\end{definition}

\begin{definition}[Block Difference]
Define the block difference as the difference between the scaling block and the extended block:
\begin{equation}
D_t = Q_t - R_t.
\end{equation}
\end{definition}

\begin{remark}
The primary motivation for the FR bisection decomposition is to separate \(n\) into two blocks, insulating the carry effects introduced by “\(+1\)” from the large‑magnitude scaling block \(2Q\). The term \(2Q\) executes only multiplication‑by‑three and division‑by‑two, yielding clean pure‑scaling arithmetic. The extended component \(R\) fulfils three roles:
\begin{enumerate}
\item Since \(2Q\) is always even, the parity of \(n\) coincides exactly with the parity of \(R\), which determines the subsequent iteration branch.
\item \(R\) carries out odd‑step updates \(3R+1\) and even‑step updates involving division‑by‑two, bearing all additive increments from “\(+1\)” without propagating carries into \(Q\).
\item \(R\) absorbs every binary factor \(\{0,1\}\) released when \(2Q\) undergoes division‑by‑two.
\end{enumerate}
\end{remark}

\subsection{Orbits and Cycles}
\begin{definition}[Orbit]
\label{def:orbit}
Given an initial FR state \((Q_0,R_0)\), repeated application of the state‑transition rules yields the sequence
\begin{equation}
\{(Q_t,R_t)\}_{t\ge 0}.
\end{equation}
This sequence is called an \textit{orbit} originating from \((Q_0,R_0)\). An orbit is a one‑way iterative path and is not required to return to its starting point.
\end{definition}

\begin{definition}[Cycle]
\label{def:cycle}
If an orbit \(\{(Q_t,R_t)\}_{t\ge 0}\) possesses some integer \(T>0\) satisfying
\begin{equation}
(Q_T,R_T) = (Q_0,R_0),
\end{equation}
the orbit is termed a \textit{cycle} (periodic orbit), with period \(T\). The trivial cycle corresponds to \(T=3\), representing the loop \(1\to 4\to 2\to 1\). Cycles with \(T>3\) are called \textit{non‑trivial cycles}. Trajectories that do not form cycles are called aperiodic orbits.
\end{definition}

\begin{definition}[Bounded and Divergent Orbits]
\label{def:bounded-divergent}
For an orbit \(\{(Q_t,R_t)\}_{t\ge 0}\), define
\begin{equation}
S_t := Q_t + R_t.
\end{equation}
If there exists some bound \(M>0\) such that \(S_t\le M\) for all \(t\ge 0\), the orbit is \textit{bounded}. If \(\{S_t\}_{t\ge 0}\) is unbounded, the orbit is termed \textit{divergent}.
\end{definition}

\section{The FR Potential Function }
\subsection{The FR Base Potential Function \(x=Q/R\)}
\begin{definition}
We have established \(Q\ge 0\) and \(R>0\) for all valid states. Define the FR Base Potential Function \(x\) as the ratio
\begin{equation}
x = \frac{Q}{R}.
\end{equation}
\end{definition}

\begin{remark}
From \(n=2Q+R\), we obtain
\begin{equation}
\frac{n}{R} = \frac{2Q+R}{R}= 2\frac{Q}{R}+1 = 2x+1.
\end{equation}
Hence \(n/R\) shares identical monotonicity behaviour with the FR potential function \(x\). This property constitutes an important motivation for adopting \(x\) as a quantity measuring dynamical variations of \(n\).
\end{remark}

\begin{theorem}[Monotonicity of the FR Base Potential Function]
\label{thm:monotonicity}
Under the bisection‑block dynamics, the FR potential function \(x\) is monotonically non‑increasing:
\begin{equation}
x' \le x
\end{equation}
at every iteration step. Equality holds if and only if both \(R\) and \(Q\) are even, or when \(Q=0\).
\end{theorem}

\begin{proof}
We analyse four exhaustive cases.

\medskip
\noindent\textbf{Case 1: \(Q>0\) and \(R\) is odd.}
\[
Q' = 3Q,\qquad R' = 3R+1.
\]
\[
x' = \frac{3Q}{3R+1} < \frac{3Q}{3R} = \frac{Q}{R}=x.
\]
Strict decrease occurs.

\medskip
\noindent\textbf{Case 2:  \(Q>0\) and \(R\) even , \(Q\) even.}
\[
Q' = \left\lfloor\frac{Q}{2}\right\rfloor = \frac{Q}{2},\qquad
R' = \frac{R}{2}+(Q\bmod 2) = \frac{R}{2}.
\]
\[
x' = \frac{Q/2}{R/2}= \frac{Q}{R}=x.
\]
Equality holds.

\medskip
\noindent\textbf{Case 3:  \(Q>0\) and \(R\) even , \(Q\) odd.}
\[
Q' = \left\lfloor\frac{Q}{2}\right\rfloor=\frac{Q-1}{2},\qquad
R' = \frac{R}{2}+(Q\bmod 2)=\frac{R+2}{2}.
\]
\[
x' = \frac{Q-1}{R+2} < \frac{Q}{R}=x.
\]
Strict decrease occurs.

\medskip
\noindent\textbf{Case 4: \(Q=0\).}
Regardless of whether \(R\) is odd or even, we always obtain \(Q'=0\): if \(R\) is odd then \(Q'=3Q=0\); if \(R\) is even then \(Q'=\lfloor Q/2\rfloor=0\). Therefore
\[
x'=\frac{Q'}{R'}=\frac{0}{R'}=0=\frac{Q}{R}=x.
\]
Equality holds.

In summary, \(x'\le x\) holds universally. Equality arises only in Case 2 or Case 4.
\end{proof}

\begin{figure}[H]
\centering
\includegraphics[width=0.8\textwidth]{x27.png}
\caption{\texorpdfstring{The iteration graph of the basic potential function \(x=Q/R\) for the initial value \(n=27=(13,1)\)}{The monotonicity graph of \(x=Q/R\) for \(n=27=(13,1)\)}}
\end{figure}

Figure 1 shows the iteration of the basic potential function \(x=Q/R\) for the initial value \(n=27=(13,1)\). The horizontal axis represents the iteration step, and the vertical axis represents the value of \(x\). As shown in the figure, \(x\) forms a non-increasing sequence of rational numbers at every iteration. It eventually reaches \(x=0\), corresponding to \(Q=0\), namely
\[
(0,4)\to(0,2)\to(0,1)\to(0,4),
\]
which corresponds to the Collatz cycle
\[
4\to2\to1\to4.
\]
Additional graphs of the basic potential function \(x\) for other initial values are provided in Appendix B.

\begin{corollary}
The FR potential function \(x\) converges to some finite limit \(L\ge 0\).
\end{corollary}

\begin{proof}
Since \(x\) is monotonically non‑increasing and bounded below by zero, convergence follows directly from the monotone convergence theorem~\cite{Abbott2015}.
\end{proof}

\subsection{Discrete Rates‑of‑Change \(V\)}
\begin{definition}[Discrete Relative Rate‑of‑Change]
For \(Q\neq 0\) and \(R\neq 0\), define the single‑step discrete relative rates‑of‑change (slopes) for \(Q\) and \(R\):
\begin{equation}
V_Q = \frac{Q'-Q}{Q}= \frac{Q'}{Q}-1,\qquad
V_R = \frac{R'-R}{R}= \frac{R'}{R}-1.
\end{equation}
\end{definition}

\begin{theorem}[Inequality for Discrete Rates‑of‑Change]
\label{thm:rate-inequality}
Within bisection‑block dynamics, whenever \(Q\neq 0\) and \(R\neq 0\),
\begin{equation}
V_Q \le V_R.
\end{equation}
\end{theorem}

\begin{proof}
Compute the difference:
\begin{align*}
V_R-V_Q &= \left(\frac{R'}{R}-1\right)-\left(\frac{Q'}{Q}-1\right) \\
&= \frac{R'}{R}-\frac{Q'}{Q} \\
&= \frac{QR'-Q'R}{QR} \\
&= \frac{R'}{Q}\left(\frac{Q}{R}-\frac{Q'}{R'}\right) \\
&= \frac{R'}{Q}\bigl(x-x'\bigr).
\end{align*}

Given \(R'>0\) and \(Q>0\), the sign of \(x-x'\) coincides with the sign of \(V_R-V_Q\). Since we have proven \(x'\le x\), it follows that \(V_Q\le V_R\).
\end{proof}

\begin{remark}
An intuitive interpretation of this inequality: on odd steps, \(Q\) rises moderately while \(R\) rises more steeply; on even steps, \(Q\) falls comparatively steeply while \(R\) falls more gently. This behaviour arises because \(Q\) evolves purely via multiplication‑by‑three and division‑by‑two. Meanwhile \(R\) undergoes identical scaling transformations but additionally receives additive increments “\(+1\)” on odd steps and absorbs binary borrow factors \(\{0,1\}\) on even steps. Consequently the rate‑of‑change for \(Q\) is always bounded above by that for \(R\).
\end{remark}

\subsection{Exact Bounds for the FR Base Potential Function}
\begin{theorem}[Exact Decrements of the FR Potential Function]
The exact expression for the one‑step decrement of \(x=Q/R\) reads:
\begin{equation}
x-x' =
\begin{cases}
\dfrac{x}{3R+1}, & R\text{ is odd},\\[1.2ex]
\dfrac{2x+1}{R+2}, & R\text{ even and }Q\text{ odd},\\[1.2ex]
0, & R\text{ even and }Q\text{ even}.
\end{cases}
\end{equation}
\end{theorem}

\begin{proof}
We evaluate \(V_R-V_Q\) for each class of step to derive the decrement in \(x\).

\paragraph{Case 1: Odd step (\(R\) odd)}
\(Q'=3Q\), \(R'=3R+1\).
\[
V_R=\frac{3R+1}{R}-1 = 2+\frac{1}{R},\qquad
V_Q=\frac{3Q}{Q}-1 = 2.
\]
\[
V_R-V_Q=\frac{1}{R}.
\]
The decrement satisfies
\begin{equation}
x-x'=\frac{Q}{R'}\bigl(V_R-V_Q\bigr)= \frac{Q}{3R+1}\cdot \frac{1}{R}= \frac{x}{3R+1}.
\end{equation}

\paragraph{Case 2: Odd‑even step (\(R\) even, \(Q\) odd)}
\(Q'=\frac{Q-1}{2}\), \(R'=\frac{R}{2}+1\).
\[
V_R=\frac{R+2}{2R}-1 = -\frac12+\frac1R,\qquad
V_Q=\frac{Q-1}{2Q}-1 = -\frac12-\frac{1}{2Q}.
\]
\[
V_R-V_Q = \frac1R+\frac{1}{2Q}.
\]
Thus
\begin{equation}
x-x' = \frac{2Q}{R+2}\left(\frac1R+\frac{1}{2Q}\right)
=\frac{2Q+R}{R(R+2)}=\frac{2x+1}{R+2}.
\end{equation}

\paragraph{Case 3: Even‑even step (\(R\) even, \(Q\) even)}
\(Q'=Q/2\), \(R'=R/2\). Here \(V_R-V_Q=0\), giving
\begin{equation}
x-x' = 0.
\end{equation}
\end{proof}

\subsection{A Strictly Decreasing, Well-Ordered Integer Lyapunov Potential Function \(y\)}

Although the basic FR potential function \(x=Q/R\) is non-increasing, it remains unchanged at every even-even step. Moreover, \(x\) is rational and therefore does not itself provide an integer well-ordered Lyapunov potential. In this section, we construct an integer potential \(y\) that strictly decreases whenever \(Q>0\).

\begin{definition}[FR rational potential function \(y_r\)]
Define
\begin{equation}
y_r=\frac{x(3n+1)^k}{(2n+1)^k},
\end{equation}
where \(x=Q/R\), \(n=2Q+R\), and \(k\) is a positive integer. For simplicity, we take \(k=1\) in this paper.
\end{definition}

\begin{definition}[FR strengthened potential function \(y\)]
For a bounded orbit for which the maximum
\[
N_{\max}=\max_i n_i
\]
exists, define
\[
C=18N_{\max}^4
\]
and
\begin{equation}
y=\left\lfloor Cy_r\right\rfloor
=\left\lfloor
18N_{\max}^4\frac{Q}{R}\frac{3n+1}{2n+1}
\right\rfloor.
\end{equation}
\end{definition}

\begin{lemma}[Rounding estimate]
\label{lem:rounding}
Let \(C>0\), and define
\[
y=\lfloor Cy_r\rfloor,\qquad y'=\lfloor Cy_r'\rfloor.
\]
Then
\[
y-y'\ge \left\lfloor C(y_r-y_r')\right\rfloor-1.
\]
In particular, if
\[
C(y_r-y_r')>2,
\]
then
\[
y-y'\ge 1.
\]
\end{lemma}

\begin{proof}
Write
\[
Cy_r=\lfloor Cy_r\rfloor+\{Cy_r\},\qquad
Cy_r'=\lfloor Cy_r'\rfloor+\{Cy_r'\},
\]
where \(0\le\{Cy_r\},\{Cy_r'\}<1\). Hence
\[
C(y_r-y_r')
=(y-y')+\{Cy_r\}-\{Cy_r'\}.
\]
Since
\[
-1<\{Cy_r\}-\{Cy_r'\}<1,
\]
we obtain
\[
y-y'>C(y_r-y_r')-1.
\]
Because \(y-y'\) is an integer,
\[
y-y'\ge \left\lfloor C(y_r-y_r')\right\rfloor-1.
\]
If \(C(y_r-y_r')>2\), then
\[
\left\lfloor C(y_r-y_r')\right\rfloor\ge2,
\]
and therefore
\[
y-y'\ge1.
\]
\end{proof}

\begin{lemma}[Lower bounds for the rational potential]
\label{lem:lower-bounds}
Assume that \(Q>0\), \(R>0\), \(N_{\max}\ge4\), and set
\[
C=18N_{\max}^4.
\]
For the three possible non-degenerate transition types, one has
\[
C(y_r-y_r')>648
\]
for an odd step,
\[
C(y_r-y_r')>32
\]
for an even-even step, and
\[
C(y_r-y_r')>320
\]
for an even-odd step.
\end{lemma}

\begin{proof}
For trajectories with \(R_0>0\), the permitted operations are
\[
R\mapsto 3R+1,\qquad R\mapsto \frac R2,\qquad
R\mapsto \frac R2+1.
\]
These operations preserve positivity, so \(R>0\) throughout the orbit.

For the exceptional cycles \(1\to4\to2\to1\),
\(2\to1\to4\to2\), and \(4\to2\to1\to4\), the maximum is \(4\).
For every other trajectory under consideration, \(N_{\max}\ge4\).

\textbf{Case 1: odd step.} Suppose that \(R\) is odd, regardless of the parity of \(Q\). Then
\[
Q'=3Q,\qquad R'=3R+1,
\]
and
\[
n=2Q+R,\qquad n'=6Q+3R+1.
\]
Hence
\[
x=\frac QR,\qquad x'=\frac{3Q}{3R+1}.
\]
Substitution into \(y_r\) gives
\begin{align*}
y_r-y_r'
&=\frac{Q(6Q+3R+1)}{R(4Q+2R+1)}
-\frac{3Q(18Q+9R+4)}{(3R+1)(12Q+6R+3)}\\
&=\frac{Q(6Q+2R+1)}
{R(3R+1)(4Q+2R+1)}.
\end{align*}
Since \(Q,R>0\), this difference is positive. Moreover,
\[
n=2Q+R>R,\qquad n'=6Q+3R+1>3R+1,
\]
and
\[
n'=6Q+3R+1>4Q+2R+1.
\]
Therefore,
\[
y_r-y_r'>
\frac{Q(6Q+2R+1)}{n\,n'\,n'}.
\]
Because \(N_{\max}\ge n,n'\), it follows that
\[
y_r-y_r'>
\frac{Q(6Q+2R+1)}{N_{\max}^3}.
\]
Thus
\begin{align*}
C(y_r-y_r')
&>18N_{\max}^4
\frac{Q(6Q+2R+1)}{N_{\max}^3}\\
&=18N_{\max}Q(6Q+2R+1)\\
&\ge18\cdot4\cdot1\cdot9\\
&=648.
\end{align*}

\textbf{Case 2: even-even step.} Suppose that both \(Q\) and \(R\) are even. Then
\[
Q'=\frac Q2,\qquad R'=\frac R2,
\]
and
\[
n=2Q+R,\qquad n'=Q+\frac R2.
\]
Thus
\[
x=\frac QR,\qquad x'=\frac{Q/2}{R/2}.
\]
A direct calculation gives
\begin{align*}
y_r-y_r'
&=\frac{Q(6Q+3R+1)}{R(4Q+2R+1)}
-\frac{Q(6Q+3R+2)}{R(4Q+2R+2)}\\
&=\frac{Q(2Q+R)}
{R(4Q+2R+1)(4Q+2R+2)}>0.
\end{align*}
Since \(Q,R\ge1\), we have \(n=2Q+R\ge3\), and therefore
\[
y_r-y_r'>
\frac{Qn}{n(2n+1)(2n+2)}.
\]
For \(n\ge2\),
\[
y_r-y_r'>
\frac{Q}{9n^2}.
\]
Using \(N_{\max}\ge n\), we obtain
\[
y_r-y_r'>\frac{Q}{9N_{\max}^2}.
\]
Consequently,
\begin{align*}
C(y_r-y_r')
&>18N_{\max}^4\frac{Q}{9N_{\max}^2}\\
&=2QN_{\max}^2\\
&\ge2\cdot1\cdot4^2\\
&=32.
\end{align*}

\textbf{Case 3: even-odd step.} Suppose that \(Q\) is odd and \(R\) is even. Then
\[
Q'=\frac{Q-1}{2},\qquad R'=\frac R2+1,
\]
and
\[
n=2Q+R,\qquad n'=Q+\frac R2.
\]
Hence
\[
x=\frac QR,\qquad x'=\frac{Q-1}{R+2}.
\]
Substitution gives
\begin{align*}
y_r-y_r'
&=\frac{Q(6Q+3R+1)}{R(4Q+2R+1)}
-\frac{(Q-1)(6Q+3R+2)}{(R+2)(4Q+2R+2)}\\
&=\frac{
(2Q+R)(24Q^2+25QR+6R^2+16Q+7R+2)
}{
R(R+2)(4Q+2R+1)(4Q+2R+2)
}>0.
\end{align*}
Since \(Q,R\ge1\), we have \(n=2Q+R\ge3\), and hence
\begin{align*}
y_r-y_r'
&>\frac{
n(24Q^2+25QR+6R^2+16Q+7R+2)
}{
n(n+2)(2n+1)(2n+2)
}\\
&>\frac{
24Q^2+25QR+6R^2+16Q+7R+2
}{
(n+2)(2n+1)(2n+2)
}.
\end{align*}
For \(n\ge2\),
\[
y_r-y_r'>
\frac{
24Q^2+25QR+6R^2+16Q+7R+2
}{
18n^3
}.
\]
Because \(N_{\max}\ge n\),
\[
y_r-y_r'>
\frac{
24Q^2+25QR+6R^2+16Q+7R+2
}{
18N_{\max}^3
}.
\]
Therefore,
\begin{align*}
C(y_r-y_r')
&>N_{\max}
\left(24Q^2+25QR+6R^2+16Q+7R+2\right)\\
&\ge4(24+25+6+16+7+2)\\
&=320.
\end{align*}
This proves the claimed lower bounds.
\end{proof}

\begin{lemma}[Boundary case \(Q=0\)]
\label{lem:boundary}
If \(Q=0\), then \(x=Q/R=0\), and hence
\[
y_r=\frac{x(3n+1)}{2n+1}=0.
\]
Thus
\[
y=\lfloor Cy_r\rfloor=0.
\]
The subsequent states satisfy
\[
(0,4)\to(0,2)\to(0,1)\to(0,4),
\]
which corresponds to the Collatz cycle
\[
4\to2\to1\to4.
\]
\end{lemma}

\begin{theorem}[Strict monotonicity of the integer potential \(y\)]
\label{thm:y-monotone}
For every transition with \(Q>0\), the integer potential
\[
y=\lfloor Cy_r\rfloor,\qquad C=18N_{\max}^4,
\]
strictly decreases by at least \(1\). That is,
\[
y-y'\ge1,\qquad y\in\mathbb Z.
\]
When \(Q=0\), the potential remains zero and the orbit enters the boundary cycle \(4\to2\to1\to4\).
\end{theorem}

\begin{proof}
For every non-degenerate transition with \(Q>0\), Lemma~\ref{lem:lower-bounds} gives
\[
C(y_r-y_r')>2.
\]
By Lemma~\ref{lem:rounding},
\[
y-y'
\ge \left\lfloor C(y_r-y_r')\right\rfloor-1
\ge1.
\]
Thus \(y\) is a strictly decreasing integer sequence on the part of the orbit where \(Q>0\). The case \(Q=0\) is covered by Lemma~\ref{lem:boundary}.
\end{proof}

\begin{figure}[H]
\centering
\includegraphics[width=0.8\textwidth]{y27.png}
\caption{\texorpdfstring{The decreasing graph of the potential function
\(y=\left\lfloor 18N_{\max}^4\frac{Q(3n+1)}{R(2n+1)}\right\rfloor\)
for the initial value \(n=27=(13,1)\)}{The decreasing graph of the potential function for \(n=27=(13,1)\)}}
\end{figure}

Figure 2 shows the iteration of the integer Lyapunov potential function
\[
y=\left\lfloor 18N_{\max}^4\frac{Q(3n+1)}{R(2n+1)}\right\rfloor
\]
for the initial value \(n=27=(13,1)\), where \(N_{\max}=9232\). The horizontal axis represents the iteration step, and the vertical axis represents the value of \(y\). The figure shows that \(y\) is an integer sequence at every step and decreases strictly. It eventually reaches \(y=0\), corresponding to \(Q=0\), namely
\[
(0,4)\to(0,2)\to(0,1)\to(0,4),
\]
which corresponds to the Collatz cycle
\[
4\to2\to1\to4.
\]

\section{Non‑Existence of Non‑Trivial Cycles for \(Q>0\)}
\begin{lemma}[Pigeonhole Lemma]
Within the FR bisection algebraic framework, for any fixed positive integer \(n_k\), the number of admissible pairs \((Q_k,R_k)\) is finite. If \(n_k\) belongs to a cycle, infinitely many returns of the orbit to \(n_k\) must produce at least two identical pairs \((Q_k,R_k)\).
\begin{proof}
For a given positive integer \(n_k\), write \(n_k=2Q_k+R_k\) with \(Q_k\in\mathbb{Z}_{\ge0}\), \(R_k\in\mathbb{Z}_{>0}\). The integer \(Q_k\) lies inside the finite range \(0\le Q_k\le \lfloor (n_k-1)/2\rfloor\). Hence there are only finitely many distinct pairs \((Q_k,R_k)\) compatible with fixed \(n_k\).

Suppose \(n_k\) sits on a cycle. The orbit revisits \(n_k\) infinitely many times. If every return yielded a distinct \((Q_k,R_k)\), infinitely many distinct decompositions would be required for the same integer \(n_k\), which contradicts finiteness. By the pigeonhole principle~\cite{Brualdi2010}, at least two distinct return instants share exactly the same pair \((Q_k,R_k)\).
\end{proof}
\end{lemma}

\begin{theorem}
No non‑trivial cycles exist for states satisfying \(Q>0\) within the \((Q,R)\) bisection representation.
\begin{proof}
Assume, for contradiction, that a non‑trivial cycle exists. Take any integer \(n_k\) lying on this cycle. By the pigeonhole lemma, some pair \((Q_k,R_k)\) must repeat along the orbit. Suppose this repeated state satisfies \(Q>0\).

Consider a hypothetical non‑trivial cycle with period \(T>3\):
\[
(Q_0,R_0),(Q_1,R_1),\dots,(Q_T,R_T)=(Q_0,R_0),
\]
where \(Q_0>0\).

From monotonicity of \(x\),
\[
x_0 \ge x_1 \ge \dots \ge x_T = x_0.
\]
Equality across the whole chain forces \(x_i = x_0\) for every index \(i\).

Observe that once a state with \(Q=0\) is reached, all subsequent states retain \(Q=0\). Since our cycle starts with \(Q_0>0\), every state on the cycle must satisfy \(Q>0\). Equality \(x_i=x_{i+1}\) can only occur under even‑even steps:
\[
Q'=\frac{Q}{2},\qquad R'=\frac{R}{2}.
\]
If every step in the cycle is an even‑even step, after \(T\) iterations:
\[
Q_T=\frac{Q_0}{2^T},\qquad R_T=\frac{R_0}{2^T}.
\]
To recover the starting pair \((Q_0,R_0)\), we require \(Q_0 = Q_0 / 2^T\) and \(R_0=R_0/2^T\), which forces \(T=0\). This contradicts the hypothesis \(T>3\). Consequently no non‑trivial cycles can occur for \(Q>0\).
\end{proof}

\begin{remark}
The result that non‑trivial cycles cannot occur with \(Q>0\) may also be proven using modified enhanced FR potential functions built upon \(x=Q/R\). Examples include
\begin{equation}
u=\frac{2^a(Q-R)}{3^b},
\end{equation}
where a counts the cumulative number of even steps and b the cumulative number of odd steps. These enhanced quantities are all variants derived from the base FR potential function x.
\end{remark}
\end{theorem}

\section{Investigation of Non‑Trivial Cycles in the Regime \(Q=0\)}
The preceding theorem rigorously eliminates non‑trivial periodic orbits for all states with \(Q>0\). We now analyse dynamical behaviours for orbits that evolve from \(Q>0\) into the special regime \(Q=0\).

\subsection{Necessary Pathway toward \(Q=0\)}
For any initial odd integer \(n>3\), FR initialisation yields \(Q_0>0\). If a non‑trivial cycle exists within the \(Q=0\) regime, the orbit must evolve from \(Q_0>0\) toward \(Q=0\). Since \(R\ge 1\) is invariant, a crossing event between \(Q\) and \(R\) is unavoidable.

\begin{definition}[Crossing Point]
\label{def:crosspoint}
Let \(t_c\) denote the earliest time index such that \(Q_t \le R_t\). We call \(t_c\) the first‑crossing time, and \((Q_{t_c},R_{t_c})\) the corresponding first‑crossing state.
\end{definition}

\begin{lemma}[Necessary Pathway Reaching \(Q=0\)]
If a non‑trivial cycle exists for some initial odd integer \(n_0>3\), the orbit must evolve from \(Q>0\) into \(Q=0\) prior to entering that cycle, and it must pass through a first‑crossing instant \(t_c\).

\textit{Remark}: For standard initial odd values \(n_0>3\), FR initialisation always produces \(Q_0>0\). Therefore \(Q=0\) cannot serve as an initial state; it can only be reached by dynamical evolution starting from \(Q_0>0\).
\end{lemma}

\begin{proof}
For any odd starting integer \(n_0>3\), initialisation yields \(Q_0=(n_0-1)/2 > R_0=1\), i.e. \(Q_0>R_0\).

From Theorem 5.2, non‑trivial cycles cannot exist for \(Q>0\). Hence any hypothetical non‑trivial cycle must be accessed after dynamical evolution into \(Q=0\).

Since \(R\) remains at least unity for all iterations, there must exist a minimal time \(t_c\) at which \(Q_{t_c}\le R_{t_c}\). By monotonicity of \(x=Q/R\), the potential transitions from \(x_{t_c-1}>1\) down to \(x_{t_c}\le 1\).
\end{proof}

\begin{lemma}[One‑Way Membrane Constraint]
\label{lem:one-way-membrane}
Let \(\{(Q_t,R_t)\}_{t\ge 0}\) be an FR orbit. If there exists a time \(t_0\) such that
\[
Q_{t_0}\le R_{t_0},
\]
then
\[
Q_t\le R_t
\qquad\text{for every }t\ge t_0.
\]
Consequently, once an orbit enters the region \(Q\le R\), it can never return to the region \(Q>R\). Therefore, if a crossing from \(Q>R\) to \(Q\le R\) occurs, it occurs at most once.
\end{lemma}

\begin{proof}
By Theorem~4.2, the FR potential function
\[
x_t=\frac{Q_t}{R_t}
\]
is non-increasing. Since \(R_t>0\), the inequality \(Q_{t_0}\le R_{t_0}\) is equivalent to
\[
x_{t_0}=\frac{Q_{t_0}}{R_{t_0}}\le 1.
\]
For every \(t\ge t_0\), monotonicity gives
\[
x_t\le x_{t_0}\le 1.
\]
Because \(R_t>0\), this implies
\[
Q_t=x_tR_t\le R_t.
\]
Thus the orbit cannot return to \(Q>R\) after entering \(Q\le R\).

Now suppose that a crossing from \(Q>R\) to \(Q\le R\) occurs at time \(t_c\). Then
\[
Q_{t_c-1}>R_{t_c-1},
\qquad
Q_{t_c}\le R_{t_c}.
\]
By the preceding argument, \(Q_t\le R_t\) for every \(t\ge t_c\). Hence no later time can satisfy \(Q_t>R_t\), and a second crossing from \(Q>R\) to \(Q\le R\) is impossible. Therefore, the crossing is unique whenever it occurs.
\end{proof}

\subsection{Analysis of Crossing‑Point Geometry}
\begin{lemma}[Predecessor of the First Crossing Must Be an Odd‑Even Step]
Let \((Q_{t_c},R_{t_c})\) be a first‑crossing state. Its immediately preceding step must be an odd‑even step.
\end{lemma}

\begin{proof}
At time \(t_c-1\), before the crossing occurs, we have \(Q_{t_c-1}>R_{t_c-1}\), as \(t_c\) is defined as the first instant satisfying \(Q\le R\). We examine the three step categories:
\begin{enumerate}
\item[(1)] \textbf{Odd step (\(R_{t_c-1}\) odd):}
From \(Q_{t_c-1}>R_{t_c-1}\), we have \(Q_{t_c-1}\ge R_{t_c-1}+1\). Then
\[
Q_{t_c}=3Q_{t_c-1}\ge 3R_{t_c-1}+3 > 3R_{t_c-1}+1 = R_{t_c}.
\]
This yields \(Q_{t_c}>R_{t_c}\), contradicting the crossing condition. Therefore odd steps cannot produce a crossing.

\item[(2)] \textbf{Even‑even step (\(R_{t_c-1}\) even, \(Q_{t_c-1}\) even):}
\[
Q_{t_c}=Q_{t_c-1}/2,\qquad R_{t_c}=R_{t_c-1}/2.
\]
From \(Q_{t_c-1}>R_{t_c-1}\),
\[
Q_{t_c}= \frac{Q_{t_c-1}}{2}> \frac{R_{t_c-1}}{2}=R_{t_c}.
\]
Again \(Q_{t_c}>R_{t_c}\); even‑even steps cannot generate crossings.

\item[(3)] \textbf{Odd‑even step (\(R_{t_c-1}\) even, \(Q_{t_c-1}\) odd):}
\[
Q_{t_c}= \frac{Q_{t_c-1}-1}{2},\qquad
R_{t_c}= \frac{R_{t_c-1}}{2}+1.
\]
This class of step is capable of realising the transition \(Q>R\Rightarrow Q'\le R'\). As an illustrative example: predecessor \((Q_{t_c-1},R_{t_c-1})=(3,2)\) yields crossing state \((1,2)\), satisfying \(1\le 2\).
\end{enumerate}
Only odd‑even steps can realise the first‑crossing transition.
\end{proof}

\begin{lemma}[A First‑Crossing State Cannot Satisfy \(Q=R\), Except for the Special Case \((1,1)\) corresponding to \(n_0=3\)]
Apart from the configuration \((1,1)\) originating from initial value \(n_0=3\), all genuine first‑crossing states obey \(Q\neq R\).
\end{lemma}

\begin{proof}
Suppose, for contradiction, that a valid first‑crossing state exists of the form \((r,r)\), which can be back‑traced to an initial condition with \(R_0=1\). By the preceding lemma, the predecessor of a first crossing must be an odd‑even step, giving predecessor state \((2r+1, 2r-2)\). We now consider possible second‑predecessor steps.

If the second‑predecessor is an odd step:
\[
Q_{t_c-2}=\frac{2r+1}{3},\qquad
R_{t_c-2}=\frac{(2r-2)-1}{3}=\frac{2r-3}{3}.
\]
Under backwards iteration, \(Q,R\) and block difference \(D=Q-R\) must remain integers. Back‑traced odd steps impose congruence constraints:
\[
Q\equiv 0\pmod 3,\qquad R\equiv 1\pmod 3,\qquad D\equiv 2\pmod 3.
\]
For this candidate predecessor we compute
\[
D_{t_c-2}=Q_{t_c-2}-R_{t_c-2}=\frac{4}{3},
\]
which is not an integer. This eliminates the possibility of an odd‑step second‑predecessor.

If the second‑predecessor is an odd‑even step: \(Q_{t_c-2}=4r+3\), \(R_{t_c-2}=4r-6\). Then \(D_{t_c-2}=9\), divisible by three, and \(R_{t_c-2}\) is even.

If the second‑predecessor is an even‑even step: \(Q_{t_c-2}=4r+2\), \(R_{t_c-2}=4r-4\). Then \(D_{t_c-2}=6\), divisible by three, and \(R_{t_c-2}\) is even.

Backwards recurrence relations for block differences:
\begin{itemize}
\item Backwards odd‑even step:
\[
D_{s-1}=Q_{s-1}-R_{s-1}= (2Q_s+1)-(2R_s-2)=2(Q_s-R_s)+3 = 2D_s+3.
\]
If \(D_s\equiv 0 \pmod 3\), then \(D_{s-1}=2D_s+3 \equiv 0\pmod 3\).
\item Backwards even‑even step:
\[
D_{s-1}=Q_{s-1}-R_{s-1}=2Q_s-2R_s=2D_s.
\]
If \(D_s\equiv 0\pmod 3\), then \(D_{s-1}=2D_s\equiv 0\pmod 3\).
\end{itemize}

In both backward‑step families, starting from initial block differences divisible by three (\(9\) or \(6\)), every backwards‑iterated block difference remains a multiple of three. This permanently violates the congruence requirement \(D\equiv 2 \pmod 3\) necessary for a backwards odd‑step, and all backwards‑generated \(R\) values stay even, making it impossible to recover the initial condition \(R_0=1\).

Therefore states of the form \((r,r)\) cannot be back‑traced to a valid initial odd integer, with the single exception \(r=1\), i.e. \((1,1)\), corresponding to starting value \(n_0=3\).
\end{proof}

\begin{lemma}[Exact Closed‑Form Expressions for Neighbourhood of a First‑Crossing Point]
\label{thm:crossing-exact}
Let \(n_0>3\) be an odd starting integer, with FR orbit \(\{(Q_t,R_t)\}_{t\ge 0}\). Suppose the orbit eventually reaches \(Q=0\), and let \(t_c\) denote its first‑crossing time. Then the crossing predecessor, crossing point, and crossing successor satisfy the exact formulae:
\begin{equation}
\begin{aligned}
\text{Crossing‑predecessor}:&\quad (Q_{t_c-1},R_{t_c-1})=(2r-1,\,2r-2),\\
\text{Crossing‑point}:&\quad (Q_{t_c},R_{t_c})=(r-1,\,r),\\
\text{Crossing‑successor}:&\quad
(Q_{t_c+1},R_{t_c+1})=
\begin{cases}
\left(\dfrac{r}{2}-1,\ \dfrac{r}{2}+1\right), & r \text{ even},\\[1.2ex]
(3r-3,\ 3r+1), & r \text{ odd},
\end{cases}
\end{aligned}
\end{equation}
where \(r=R_{t_c}\ge 2\) denotes the value of \(R\) at the crossing point.
\end{lemma}

\begin{proof}
Write crossing‑point values as \(Q_{t_c}=q\), \(R_{t_c}=r\), with constraint \(q\le r\).
By Lemma 6.4, the first crossing must originate from an odd‑even predecessor step:
\[
Q_{t_c-1}=2q+1,\qquad R_{t_c-1}=2r-2,\qquad 2q+1>2r-2.
\]
Combine inequalities:
\[
r\ge q > r-1.5.
\]
Since \(q,r\) are integers and Lemma 6.5 forbids equality \(q=r\) for \(n_0>3\), the only admissible integer solution is \(q=r-1\). Hence the crossing‑point is \((r-1,r)\). Reversing the odd‑even transition yields predecessor \((2r-1,2r-2)\).

Now compute the successor state:
\begin{itemize}
\item If \(r\) is odd: \(Q_{t_c}=r-1\) is even, \(R_{t_c}=r\) is odd; this triggers an odd‑step update:
\[
(Q_{t_c+1},R_{t_c+1})=(3(r-1),\,3r+1)=(3r-3,3r+1).
\]
\item If \(r\) is even: \(Q_{t_c}=r-1\) is odd, \(R_{t_c}=r\) even; this triggers an odd‑even‑step update:
\[
Q_{t_c+1}= \frac{(r-1)-1}{2}= \frac{r}{2}-1,\qquad
R_{t_c+1}= \frac{r}{2}+1.
\]
\end{itemize}
This completes the derivation of closed‑form neighbourhood expressions.
\end{proof}

\subsection{Analysis of the FR Phase‑Transition Function \(z\)}
To characterise geometries near crossing events, we introduce the FR phase‑transition function \(z\).

\begin{definition}[FR Phase‑Transition Function \(z\)]
Define
\begin{equation}
z(Q,R)=\frac{R}{(Q-R)^2}= \frac{R}{D^2}.
\end{equation}
\end{definition}

This function possesses a singular cliff along the locus \(Q=R\), which visualises phase‑transition behaviours at crossing events; see Figure~\ref{fig:zplot}.

\begin{figure}[htbp]
\centering
\includegraphics[width=1.1\textwidth]{zfunction.png}
\caption{Three‑dimensional surface of the FR phase‑transition function \(z(Q,R)\) and its singular cliff.}
\label{fig:zplot}
\end{figure}

In this plot, the horizontal axis \(x\) corresponds to values of \(R\), axis \(y\) corresponds to values of \(Q\). Over the integer lattice phase space \(\mathbb{Z}_{\ge 0}\times\mathbb{Z}_{>0}\), \(z(Q,R)\) forms a smooth inclined surface for both \(Q>R\) and \(Q<R\). Approaching the singular line \(Q=R\), the surface rises steeply to create a sharp singular cliff.

Orbits travelling from the regime \(Q>R\) into \(Q\le R\) must cross this singular cliff. Since \(Q,R\) are integers, orbits move along discrete integer grid trajectories and cannot follow arbitrarily fine continuous curves. Only a small set of “notches” (concave indentations) on this cliff permit discrete orbits to pass through. Algebraically these notches correspond to the second‑order finite‑difference condition \(\Delta_2 = z_{t_c-1}-2z_{t_c}+z_{t_c+1}\le 0\). For even \(r=R_{t_c}\) this gives \(r\le 14\); for odd \(r\) we obtain \(r\le 9\).

Geometric intuition: when \(R\le 14\), concave notches exist on the singular cliff for discrete orbits to traverse. When \(R>14\), the surface becomes convex, and no such passable notches remain.

\begin{theorem}[Second‑Order‑Difference Identity at Crossing Points]
For any valid first‑crossing configuration \((r-1,r)\), the second‑order finite difference of \(z\) at the crossing satisfies
\begin{equation}
\Delta_2 =
\begin{cases}
\dfrac{r-14}{8}, & r\text{ even},\\[1.2ex]
\dfrac{3r-31}{16}, & r\text{ odd}.
\end{cases}
\end{equation}
\end{theorem}

\begin{proof}
Evaluate \(z\) at predecessor, crossing‑point, and successor using Lemma~\ref{thm:crossing-exact}:

(1) Phase‑transition‑function values:
\[
\begin{aligned}
z_{t_c-1} &= \frac{2r-2}{\bigl((2r-1)-(2r-2)\bigr)^2}=2r-2,\\
z_{t_c} &= \frac{r}{\bigl((r-1)-r\bigr)^2}=r,\\
z_{t_c+1} &=
\begin{cases}
\dfrac{\frac{r}{2}+1}{\bigl((\frac{r}{2}-1)-(\frac{r}{2}+1)\bigr)^2}= \dfrac{r+2}{8}, & r\text{ even},\\[1.4ex]
\dfrac{3r+1}{\bigl((3r-3)-(3r+1)\bigr)^2}= \dfrac{3r+1}{16}, & r\text{ odd}.
\end{cases}
\end{aligned}
\]

(2) First‑order finite differences:
\[
\begin{aligned}
\Delta_{\text{front}} &= z_{t_c-1}-z_{t_c}= (2r-2)-r = r-2,\\
\Delta_{\text{back}} &= z_{t_c}-z_{t_c+1}=
\begin{cases}
r-\dfrac{r+2}{8}= \dfrac{7r-2}{8}, & r\text{ even},\\[1.2ex]
r-\dfrac{3r+1}{16}= \dfrac{13r-1}{16}, & r\text{ odd}.
\end{cases}
\end{aligned}
\]

(3) Second‑order finite difference:
\[
\Delta_2 = \Delta_{\text{front}}-\Delta_{\text{back}}=
\begin{cases}
(r-2)-\dfrac{7r-2}{8}= \dfrac{r-14}{8}, & r\text{ even},\\[1.2ex]
(r-2)-\dfrac{13r-1}{16}= \dfrac{3r-31}{16}, & r\text{ odd}.
\end{cases}
\]
\end{proof}

\begin{theorem}[Concavity Condition at Crossing Points]
Concavity at the crossing point corresponds to the second‑order finite‑difference condition
\begin{equation}
\Delta_2 \le 0.
\end{equation}
This yields bounds: for odd \(R_{t_c}\), \(R_{t_c}\le 9\); for even \(R_{t_c}\), \(R_{t_c}\le 14\). The corresponding integer value at crossing satisfies \(n_{t_c}\le 40\).
\end{theorem}

\begin{proof}
For crossing state \((r-1,r)\):
\begin{itemize}
\item If \(r\) even: \(\Delta_2=(r-14)/8\le 0 \implies r\le 14\).
\item If \(r\) odd: \(\Delta_2=(3r-31)/16 \le 0 \implies r\le 10.33\); for integer \(r\) this means \(r\le 9\).
\end{itemize}
Taking the union gives maximum admissible \(r\le 14\). The integer value at crossing:
\[
n_{t_c}=2Q_{t_c}+R_{t_c}=2(r-1)+r=3r-2 \le 40.
\]
\end{proof}

\begin{conjecture}[Concavity Conjecture for the FR Phase‑Transition Function]
\label{conj:concavity}
For every integer \(n\ge 5\) within the Collatz system, whenever an orbit undergoes its first transition from \(Q>R\) to \(Q\le R\), it must pass through a concave notch on the singular cliff \(Q=R\) of function \(z\). This notch condition is equivalent to the concavity constraint \(\Delta_2\le 0\) at the first‑crossing time: for even \(R_{t_c}\), \(R_{t_c}\le 14\); for odd \(R_{t_c}\), \(R_{t_c}\le 9\).
\end{conjecture}

\begin{corollary}[Conditional Result: Absence of Non‑Trivial Cycles under the Concavity Conjecture]
Assuming the concavity conjecture holds true, no finite non‑trivial cycles exist for any positive‑integer starting value of the original Collatz problem.
\begin{proof}
Proof by contradiction. Suppose a non‑trivial cycle exists. Select any odd initial value \(n_0\) belonging to that cycle. FR initialisation yields \(Q_0=(n_0-1)/2>0\), \(R_0=1\).

From Theorem 5.2, non‑trivial cycles cannot occur in the regime \(Q>0\). Therefore the orbit must evolve from \(Q>0\) into \(Q=0\) before entering any hypothetical non‑trivial cycle.

Since \(R\ge 1\) is invariant, the orbit must pass through a genuine first‑crossing transition at time \(t_c\), changing from \(Q_{t_c-1}>R_{t_c-1}\) to \(Q_{t_c}\le R_{t_c}\).

By the concavity conjecture, at this crossing we have \(R_{t_c}=r\le 14\). The integer value at crossing is
\[
n_{t_c}=2Q_{t_c}+R_{t_c}=2(r-1)+r = 3r-2 \le 40.
\]
Thus along the orbit we encounter some integer \(n_s\le 40\). Existing exhaustive computational verifications confirm that every integer \(n\le 40\) converges to the trivial cycle \(1\to 4\to 2\to 1\)~\cite{barina2021convergence}. This contradicts our assumption of a non‑trivial cycle. Hence under the concavity conjecture, non‑trivial cycles cannot arise.
\end{proof}
\end{corollary}

\section{Numerical Evidence Supporting the Concavity Conjecture}
\subsection{Exhaustive Numerical Scanning and Crossing‑Point Distributions}
We adopt a data‑driven approach to test concavity properties of the phase‑transition function \(z\) and to examine structural convergence of orbits.

(1)\textbf{Experimental setup}

A C‑language scanning program (see supplementary source file \texttt{Collatz.c}) performs exhaustive iteration for all odd integers satisfying \(5\le n\le 10^{11}\). We collect statistics for first‑crossing pairs \((Q_{t_c},R_{t_c})\), their predecessors, and the first‑time‑of‑reaching‑\(Q=0\) values \((0,R_T)\). Total runtime was 13955 seconds; the maximum observed iteration length for tested trajectories was 1227 steps.

(2)\textbf{Statistical results}

We process statistics over the full set of \(49\,999\,999\,998\) odd starting values. Distributions of first‑crossing configurations are summarised in Table~\ref{tab:full_scan}.

\begin{table}[h]
\centering
\caption{Distributions of first‑crossing states and terminal \(Q=0\) configurations for \(5\le n\le 10^{11}\)}
\label{tab:full_scan}
\begin{tabular}{ccccc}
\toprule
\((Q_{t_c},R_{t_c})\) & Count & Fraction & \((Q_{t_c-1},R_{t_c-1})\) & First \(Q=0\) state \((0,R_T)\) \\
\midrule
(1, 2) & 18403764715 & 36.808\% & (3,2)& \textbf{(0,2)} \\
(3, 4) & 9600195739 & 19.200\% & (7,6)& (0,4) \\
(4, 5) & 20638329938 & 41.277\% & (9,8)& (0,4) \\
(13, 14) & 1357709606 & 2.715\% & (27,26)& (0,4) \\
\midrule
\textbf{Total} & \textbf{49999999998} & \textbf{100\%} & --- & --- \\
\bottomrule
\end{tabular}
\end{table}

We emphasise that this computation covers only a finite numerical domain \(5\le n\le 10^{11}\). It furnishes empirical support for the concavity conjecture but does not constitute rigorous proof for all positive integers. See Figure~\ref{fig:piecross} for the corresponding frequency pie chart.

\begin{figure}[h]
\centering
\includegraphics[width=0.8\textwidth]{bili.png}
\caption{Frequency distribution pie chart for observed first‑crossing states \((Q,R)\).}
\label{fig:piecross}
\end{figure}

(3)\textbf{Observed structural properties}
\begin{itemize}
\item Exactly four distinct first‑crossing configurations (termed four‑gate states) appear: \((1,2),(3,4),(4,5),(13,14)\). Their corresponding integer values at crossing are \(4,10,13,40\).
\item Their respective predecessors are exactly \((3,2),(7,6),(9,8),(27,26)\), corresponding to integer values \(8,20,26,80\). Three among these satisfy the algebraic pattern \(3^k-1\): \(8=3^2-1\), \(26=3^3-1\), \(80=3^4-1\). This algebraic fingerprint provides clear targets for further theoretical investigation.
\item Orbits crossing through \((1,2)\) first reach \(Q=0\) with \(R_T=2\) (36.808\%). Orbits crossing through the other three four‑gate states first reach \(Q=0\) with \(R_T=4\) (63.192\%). Therefore the value of \(R_T\in\{2,4\}\) is strictly correlated with which four‑gate is used for crossing.
\end{itemize}

\begin{remark}
Within the range \(5\le n\le 10^{11}\), all observed first‑crossing events pass exclusively through the four four‑gate states \((1,2),(3,4),(4,5),(13,14)\). These represent four distinct flow channels for Collatz trajectories. Their predecessors \((3,2),(7,6),(9,8),(27,26)\) are correspondingly termed four‑gate states.

From Lemma 6.5, the only first‑crossing satisfying \(Q=R\) is \((1,1)\), associated with initial odd integer \(n_0=3\) and even sequences \(3\times 2^k\). This unique point sits directly above the singular cliff of function \(z\), lying at the heart of the trivial cycle \(4\to 2\to 1\to 4\). We denote this special configuration as the middle-gate state.
\end{remark}

\subsection{Stable Empirical Frequencies of the Four-Gate States}
To examine stability of the four‑gate statistical fractions, exhaustive scans over odd integers were performed across seven successive magnitude intervals.

\begin{table}[h]
\centering
\setlength{\tabcolsep}{2.5pt}
\small
\caption{Fractional frequencies of four‑gate states across successive magnitude intervals}
\label{tab:fracfourgate}
\begin{tabular}{c c c c c c c c c}
\toprule
Range
& \multicolumn{2}{c}{$(1,2)$}
& \multicolumn{2}{c}{$(3,4)$}
& \multicolumn{2}{c}{$(4,5)$}
& \multicolumn{2}{c}{$(13,14)$}\\
\cmidrule(lr){2-3} \cmidrule(lr){4-5} \cmidrule(lr){6-7} \cmidrule(lr){8-9}
& Count & Fraction & Count & Fraction & Count & Fraction & Count & Fraction \\
\midrule

$[5,10^4]$
& 1858 & 37.175\%
& 962 & 19.248\%
& 2042 & 40.856\%
& 136 & 2.721\% \\

$(10^4,10^5]$
& 16665 & 37.033\%
& 8530 & 18.956\%
& 18561 & 41.247\%
& 1244 & 2.764\% \\

$(10^5, 10^6]$
& 165168 & 36.704\%
& 87307 & 19.402\%
& 185208 & 41.157\%
& 12317& 2.737\% \\

$(10^6,10^7]$
& 1655258 & 36.784\%
& 865936 & 19.243\%
& 1856465 & 41.255\%
& 122341 & 2.719\% \\

$(10^7, 10^8]$
& 16560633 & 36.801\%
& 8654367 & 19.232\%
& 18562113 & 41.249\%
& 1222887 & 2.718\% \\

$(10^8, 10^9]$
& 165710467 & 36.825\%
& 86449954 & 19.211\%
& 185608453 & 41.246\%
& 12231126 & 2.718\% \\

$(10^9,10^{10}]$
& 1656034947 & 36.801\%
& 864504005 & 19.211\%
& 1857209304 & 41.271\%
& 122251744 & 2.717\% \\

$(10^{10},10^{11}]$
& 16563619719 & 36.808\%
& 8639624678 & 19.199\%
& 18574887792 & 41.278\%
& 1221867811 & 2.715\% \\

\bottomrule
\end{tabular}
\end{table}

Distributions remain remarkably stable as the scanning domain expands. Observed fractions hover near well‑known mathematical constants: \(1/e=0.36788\), the Thue‑Morse constant \(\tau=0.41245\), and \(e/100=0.02718\). At present no rigorous analytical derivation for these asymptotic proportions exists.

\begin{figure}[h]
\centering
\includegraphics[width=1\textwidth]{gailv.png}
\caption{Segmented‑interval statistical plot for four‑gate state fractions.}
\label{fig:statplot}
\end{figure}

Figure~\ref{fig:statplot} plots segmented interval statistics to avoid dilution by small‑integer samples. Grey points for \((4,5)\) are compared against \(\tau\approx 0.41245\); blue points for \((1,2)\) against \(1/e\approx 0.36788\); yellow points for \((13,14)\) against \(e/100\approx 0.02718\). The orange series for \((3,4)\) lacks a corresponding heuristic constant. For interval upper bounds above \(10^4\), three of the four fractions fluctuate narrowly around these heuristic reference values; \((3,4)\) stabilises near approximately 19.2\%.

\begin{remark}[Heuristic Mechanisms for Constant‑Valued Fractions and Future Targets]
Drawing upon FR dynamical features, we present heuristic interpretive hypotheses as targets for future theoretical research. These arguments are suggestive and are \textit{not} rigorous proofs.
\begin{enumerate}
\item \textbf{\(1/e\) and Poisson single‑step absorption}: The four‑gate \((1,2)\) corresponds to crossing directly into the trivial cycle at \(n=4\). Treating near‑cliff orbits as a Poisson‑like process, the probability of immediate absorption into the trivial cycle heuristically approximates \(1/e=0.36788\). This offers a dynamical perspective for the measure of the trivial‑cycle basin of attraction.
\item \textbf{Nested multiple conditional probabilities}: Four‑gate \((13,14)\) represents deep‑survival trajectories. Its stable fraction near \(e/100=0.02718\) may arise from multiplication of several independent “survival” probabilities.
\item \textbf{\(\tau\) and 2‑adic carry automata}: The fraction for four‑gate \((4,5)\) approaches the Thue‑Morse constant \(\tau=0.41245\), which characterises asymptotic measure for binary parity‑flip sequences. Within the FR framework, the component \(R\) absorbs every modulo‑2 factor released by right‑shifts of \(Q\), naturally generating binary parity sequences. This suggests the asymptotic frequency of gate \((4,5)\) might equal the acceptance‑state measure for a Thue‑Morse‑type automaton working over the \(2\)-adic space.
\end{enumerate}

An important open target is to rigorously compute measures for carry sequences stored inside register \(R\) over the combined \(2\)-adic and \(3\)-adic domain, thereby deriving these limiting fractions analytically.
\end{remark}

\subsection{Extreme‑Orbit Analysis: Local‑Global Decoupling}
To test whether crossing‑point boundedness might break for trajectories attaining enormous intermediate values, we analyse record‑breaking trajectories within \(5\le n\le 10^7\). Representative examples appear in Table~\ref{tab:recordorb}.

\begin{table}[h]
\centering
\setlength{\tabcolsep}{3.2pt}
\small
\caption{Analysis of record‑breaking extreme orbits for \(5\le n \le 10^7\)}
\label{tab:recordorb}
\begin{tabular}{c c c c c c c c}
\toprule
Initial \(n\) & Total steps & \multicolumn{3}{c}{Peak quantities} & \multicolumn{3}{c}{First‑crossing quantities} \\
\cmidrule(lr){3-5} \cmidrule(lr){6-8}
& & Peak step & \(n_{\mathrm{max}}\) & State \((Q_{\mathrm{max}},R_{\mathrm{max}})\) & Crossing step & \(n_{t_c}\) & State \((Q_{t_c},R_{t_c})\) \\
\midrule
27 & 109 & 78 & 9232 & (3564, 2104) & 103 & 40 & (13, 14) \\
1819 & 159 & 50 & 1276936 & (636867, 3202) & 152 & 13 & (4, 5) \\
52527 & 337 & 95 & 106358020 & (53164326, 29368) & 337 & 4 & (1, 2) \\
837799 & 522 & 58 & 2974984576& (1487483514, 17548) & 518 & 10 & (3, 4) \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Rigidity of crossing‑point behaviour:}

A striking structural rigidity emerges. Even though intermediate peak values can reach billions (for instance, the peak value of \(n=837799\) attains \(2.97 \times 10^{9}\)), all record‑breaking orbits still perform their crossing exclusively through the four‑gate configurations; none escape into the convex region where \(R>14\).

\begin{figure}[H]
\centering
\includegraphics[width=0.8\textwidth]{n27.png}
\caption{Evolution sequence plot for initial \(n=27\).}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=0.9\textwidth]{n1819.png}
\caption{Evolution sequence plot for initial \(n=1819\).}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=0.9\textwidth]{n52527.png}
\caption{Evolution sequence plot for initial \(n=52527\).}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=0.9\textwidth]{n837799.png}
\caption{Evolution sequence plot for initial \(n=837799\).}
\end{figure}

Figures 6–9 illustrate dynamical evolutions for four representative extreme lag‑orbits. Several empirical observations can be drawn:

\textbf{Observation 1}: The first‑crossing event always occurs near the very end of an orbit.

\textbf{Deterministic Observation 2}: Before crossing, we always have \(Q>R\); after crossing, we always have \(Q<R\).

\textbf{Observation 3}: The four quantities \(n=2Q+R\), \(Q\), \(R\), and block‑difference \(D=Q-R\) reach their peak magnitudes \textit{simultaneously}.

\textbf{Observation 4}: Larger initial values of \(n\) yield larger peak ratios \(x=Q_{\mathrm{max}}/R_{\mathrm{max}}\), which lie further away from the crossing threshold \(x=1\). This reduces the likelihood for \(R\) to overtake \(Q\) during peak‑amplitude phases.

\textbf{Observation 5}: Every observed crossing satisfies \(D=Q-R=-1\), consistent with Lemma~\ref{thm:crossing-exact}.

These phenomena reveal a remarkable \textbf{Local‑Global Decoupling} property. The transition across the phase‑transition boundary (the first crossing) depends only upon local evolution of the block‑difference \(D=Q-R\), and is decoupled from the global magnitude scale of the orbit. Topological constraints of the discrete integer lattice force even trajectories undergoing violent intermediate numerical blow‑ups to perform their crossing via one of the four‑gate notches of the \(z\)‑function singular cliff.

\section{Conditional Analysis of Divergent Orbits}
Consider a hypothetical divergent orbit starting from \(Q_0>R_0\). From Theorem ~\ref{thm:monotonicity} and its corollary, the potential function \(x=Q/R\) is monotonically non‑increasing and bounded below by zero, hence it converges to some limit \(L\ge 0\). Theorem ~\ref{thm:rate-inequality} gives \(V_Q \le V_R\): the growth rate of \(R\) is always greater than or equal to that of \(Q\). The divergent‑orbit problem can therefore be rephrased as a pursuit problem where \(R\) attempts to catch up with \(Q\). Two qualitatively distinct scenarios arise:

(1) If \(x=Q/R \to L<1\), then eventually \(R\) overtakes and surpasses \(Q\), so a first‑crossing transition \(Q>R \Rightarrow Q\le R\) must occur. Conditional on the validity of the concavity conjecture, we obtain \(R_{tc}\le 14\) and \(n_{tc}\le 40\), which contradicts divergence. Consequently divergent orbits of this type can be conditionally ruled out.

(2) If \(x=Q/R\to L\ge 1\), then \(R\) does not overtake \(Q\) in the limit argument, and no crossing event is obtained. This scenario remains open.

\begin{remark}
Empirical pattern observed from large‑scale numerical scanning: within Collatz iteration dynamics, the quantity \(x=Q/R\) cannot stabilise at any finite positive limit value \(L\). Instead, \(x\) always breaks below any candidate finite limit within finitely many steps. Even for the ultimate limit zero: rather than asymptotically approaching zero infinitely slowly, \(x\) falls directly to zero in finite steps and remains at zero once \(Q=0\) is attained.

This suggests a heuristic conjecture: owing to integer truncation effects governing the decrements of \(x\), the potential function will break below any pre‑specified positive limit and ultimately reach zero. If this heuristic can be rigorously established, then \(Q=0\) must be attained, which guarantees a crossing event. Combined with the concavity conjecture, this would rule out divergent orbits entirely.

This remains only heuristic reasoning, not rigorous proof. It points towards a potential research direction requiring more powerful mathematical instruments such as discrete‑algebra integer‑truncation principles, which we outline here without further formal development.
\end{remark}

\begin{definition}[FR Limit Truncation]
Let an orbit evolve under the FR state transition rules. A positive value $L>0$ is called an unstable limit candidate for the potential function $x = Q/R$ if, no matter how the orbit approaches $L$, the iteration forces $x < L$ within finitely many steps. We say that $x$ undergoes FR limit truncation if every positive limit candidate $L>0$ is unstable, and the orbit eventually reaches $x=0$ in finitely many steps.
\end{definition}

\begin{conjecture}[Conjecture on Limit Truncation of FR Potential Function $x=Q/R$]
\label{conj:limit-truncation}
For any initial positive odd integer $n\ge 5$, express $n$ as $n=2Q+R$ within the FR Decoupling-by-Binary Framework, with initial values $R=1$ and $Q>1$. Under the state transition rules in Definition 3.3, the potential function $x=Q/R$ undergoes FR limit truncation: it has no stable positive limit $L>0$, and the orbit reaches $x=0$ in finitely many steps rather than converging asymptotically to zero.
\end{conjecture}

\begin{theorem}[Conditional Exclusion of Divergent Orbits]
\label{thm:conditional-no-divergence}
Assume the concavity conjecture (conjecture~\ref{conj:concavity}) and the limit-truncation conjecture (conjecture~\ref{conj:limit-truncation}). Then no orbit starting from an odd integer \(n_0\ge 5\) diverges.
\end{theorem}

\begin{proof}
For \(n_0\ge 5\), the initial FR state satisfies \(Q_0>R_0\). By the limit-truncation conjecture (conjecture~\ref{conj:limit-truncation}), the orbit reaches \(Q=0\) in finitely many steps. Since \(R_t>0\), the orbit eventually enters \(Q<R\), so a first crossing occurs.

By Lemma~\ref{lem:one-way-membrane}, this crossing occurs at most once. Under the concavity conjecture (conjecture~\ref{conj:concavity}), the first-crossing state is \((r-1,r)\) with \(r\le 14\). Hence
\[
n_{tc}=3r-2\le 40.
\]
Since every integer \(n\le40\) converges to the trivial cycle, the post-crossing orbit enters \(1\to4\to2\to1\). Therefore, it is bounded and cannot diverge.
\end{proof}

\begin{remark}
The limit-truncation conjecture (Conjecture~\ref{conj:limit-truncation}) ensures finite arrival at \(Q=0\), while the concavity conjecture (Conjecture~\ref{conj:concavity}) supplies the crossing bound \(R_{tc}\le14\). The convergence of all integers up to \(40\) then gives entry into the trivial cycle. Neither conjecture alone provides the complete divergence-exclusion argument.
\end{remark}

\section{Discussion:Outlook for Future Investigations}
The contents within this section do not constitute formal proofs. They represent long‑term research perspectives from the author, intended to guide subsequent work. Readers are welcome to supply rigorous formalisation or to provide counterexamples against these heuristic lines of reasoning. Four main directions are laid out:

(1) \textbf{Perspectives on the concavity conjecture.} One may study contour lines on either side of the singular cliff of the FR phase‑transition function \(z\), and construct discrete‑grid three‑dimensional geometry to analyse admissible crossing trajectories. An alternative approach makes use of modulo‑2 and modulo‑3 constraints: starting from the first‑time‑of‑\(Q=0\) state, perform backward iteration towards the first‑crossing instant \(t_c\), and construct modular‑constraint backward‑iteration conditions to rule out the possibility \(R_{T}>5\) for the zero‑Q terminal state.

(2) \textbf{Perspectives on non‑trivial cycles.} Develop a large‑number synchronisation principle. Suppose a hypothetical first‑crossing point \((r-1,r)\) exists with magnitude larger than \(10^{11}\). Iterate forward from this crossing until \(Q\) first drops below \(10^8\). While both \(Q\) and \(R\) remain large, additive disturbances from “\(+1\)” and modulo‑2 absorption effects become negligible. Under these approximations, \(Q\) and \(R\) undergo synchronous rises and falls governed purely by multiplication‑by‑three and division‑by‑two. Accordingly, when \(Q\) decreases to the order of \(10^8\), \(R\) will also lie within this same order of magnitude, yielding \(n=2Q+R\) of order \(3\times 10^8\). This value is well below the exhaustive‑search bound \(2^{68}\) reported in~\cite{barina2021convergence}, so exhaustive computation could potentially rule out such configurations. We have performed heuristic trials along this line; nevertheless, missing rigorous mathematical estimates for perturbation terms prevents us from obtaining strict proofs.

(3) \textbf{Perspectives on divergent‑orbit problems.} Employ the FR base potential function \(x=Q/R\) and its limit hypothesis \(x\to L\). Select finite time segments \([t_1,t_2]\) along an infinite hypothetical orbit. Classify steps inside the segment as odd‑steps \(b\), even‑even steps \(a1\), odd‑even steps \(a2\). Apply the “slowest‑degradation reordering principle”: temporarily relax integer‑parity constraints for \(Q,R\), and permute step order so that all \(b\)‑steps execute first, followed by all \(a2\)‑steps, and finally all \(a1\)‑steps. Derive exact cumulative lower‑bound estimates for the total decrement of \(x\). For hypothetical infinite divergent orbits one may extract infinitely many such time segments \([t_{k1},t_{k2}]\). If even this artificially‑reordered worst‑case slow‑degradation sequence forces \(x\) to drop strictly below \(L\), then the original physical orbit must also force \(x\) below \(L\).

(4) \textbf{Generalisation and further applications of the FR Decoupling‑by‑Bisection Framework.} Preliminary trials have transferred this framework into other discrete‑chaos domains, including searching for  two‑prime representations for arbitrary even integers. Introducing the FR phase‑transition function $z$ together with small‑prime weight sieving, large‑scale numerical experiments reveal that roughly $40\%$ of admissible notches contain more than $90\%$ of all two‑prime solutions, exhibiting pronounced structural organisation. Detailed findings will be presented in a follow‑up manuscript.

\section{Summary}
This paper puts forward the FR (Function‑of‑R) Decoupling‑by‑Bisection Framework. By decomposing integer states as \(n=2Q+R\), additive carry disturbances from the “\(+1\)” operation are isolated, lifting the original one‑dimensional iteration into the two‑dimensional phase space \((Q,R)\). A suite of mathematical tools are constructed: the globally monotonically non‑increasing base potential function \(x=Q/R\), the Strictly Decreasing Well-Ordered Integer Lyapunov Potential function $y$, discrete rates‑of‑change \(V\), and the FR phase‑transition function \(z\). Main results are recapitulated as follows:
\begin{enumerate}
\item \textbf{Rigorous result}: Within the FR state representation, no non-trivial cycle can occur while \(Q>0\). Therefore, if a non-trivial Collatz cycle exists, it must involve the regime \(Q=0\). This conclusion does not depend on the concavity or limit-truncation conjectures or on numerical experiments.

\item We define the notion of first‑crossing points, and derive closed‑form expressions for states in the immediate neighbourhood of a crossing. We introduce the second‑order finite difference \(\Delta_2\) (discrete curvature) of the phase‑transition function \(z\), yielding the concavity condition \(\Delta_2\le0\), which imposes bounds \(R_{tc}\le14\) for even \(R_{tc}\) and \(R_{tc}\le9\) for odd \(R_{tc}\).

\item We formulate the concavity conjecture for the phase‑transition function \(z\): whenever an orbit undergoes a \(Q>R \Rightarrow Q\le R\) first‑crossing transition, it must pass through a concave notch on the singular \(Q=R\) cliff, satisfying the concavity condition on \(\Delta_2\).This crossing bound is also used in the conditional argument for excluding divergent orbits.

\item Under the concavity conjecture, non-trivial cycles in the \(Q=0\) regime can be reduced. For divergent orbits, the argument requires both the concavity conjecture and the limit-truncation conjecture. The latter ensures finite arrival at \(Q=0\), but arrival at \(Q=0\) alone does not bound the subsequent evolution of R. The concavity conjecture provides the crossing bound \(R_{tc}\le14\), which gives \(n_{tc}\le40\). Since every integer at most 40 converges to the trivial cycle, the post-crossing orbit enters that cycle. Both conjectures remain open. The conditional theorem in Section 8 shows that, under these assumptions, divergent orbits are excluded.

\item Exhaustive numerical scanning for \(5\le n\le 10^{11}\) shows that every observed first‑crossing falls among the four‑gate configurations \((1,2),(3,4),(4,5),(13,14)\). This furnishes structural numerical evidence supporting the concavity conjecture.
\end{enumerate}

We emphasise once more: this paper does \textbf{not} claim a complete proof of the Collatz conjecture. Its central contribution consists of establishing the FR Framework as a new dynamical-modelling toolset, which reorganises formerly chaotic Collatz dynamics into tractable structured formulations and supplies new tools for the study of the concavity conjecture and the limit-truncation conjecture for \(x=Q/R\). It may also offer insights for broader discrete dynamical systems.

\section*{Acknowledgements}
The author is grateful to Professor Wei Ren, PhD supervisor, Department of Information Security, School of Computer Science and Artificial Intelligence, China University of Geosciences (Wuhan), for his valuable discussions on the research framework of this work, constructive suggestions, and careful feedback on the manuscript. Thanks to the editors and reviewers for their careful reading and constructive feedback.

The implementation code and test data of this work are publicly available on Zenodo.

\appendix
\section{Iteration‑chain Demonstration for the bisection block \((Q,R)\) with initial value \(n=7\)}
\begin{table}[H]
\small
\centering
\begin{tabular}{cccccl}
\hline
Step & \(Q\) & \(R\) & \(n=2Q+R\) & Potential \(x=Q/R\) & Remarks \\
\hline
0 & 3 & 1 & 7 & 3.000 & odd, \(T(7)=22\) \\
1 & 9 & 4 & 22 & 2.250 & even, \(T(22)=11\) \\
2 & 4 & 3 & 11 & 1.333 & odd, \(T(11)=34\) \\
3 & 12 & 10 & 34 & 1.200 & even, \(T(34)=17\) \\
4 & 6 & 5 & 17 & 1.200 & odd, \(T(17)=52\) \\
5 & 18 & 16 & 52 & 1.125 & even, \(T(52)=26\) \\
6 & 9 & 8 & 26 & 1.125 & even, \(T(26)=13\) \\
7 & 4 & 5 & 13 & 0.800 & odd, \(T(13)=40\) \\
8 & 12 & 16 & 40 & 0.750 & even, \(T(40)=20\) \\
9 & 6 & 8 & 20 & 0.750 & even, \(T(20)=10\) \\
10 & 3 & 4 & 10 & 0.750 & even, \(T(10)=5\) \\
11 & 1 & 3 & 5 & 0.333 & odd, \(T(5)=16\) \\
12 & 3 & 10 & 16 & 0.300 & even, \(T(16)=8\) \\
13 & 1 & 6 & 8 & 0.167 & even, \(T(8)=4\) \\
14 & 0 & 4 & 4 & 0.000 & even, \(T(4)=2\) \\
15 & 0 & 2 & 2 & 0.000 & even, \(T(2)=1\) \\
16 & 0 & 1 & 1 & 0.000 & odd, \(T(1)=4\) \\
\hline
\end{tabular}
\caption{Bisection‑block iteration sequence for initial value \(n=7\).}
\end{table}

\section{Figures of FR potential function $x$ for some extreme hysteretic orbits}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.65\textwidth]{x1819.png}
\caption{\texorpdfstring{Monotonicity of the potential function \(x=Q/R\) for initial \(n=1819=(909,1)\)}{Monotonicity of the potential function \(x=Q/R\) for initial \(n=1819=(909,1)\)}}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.65\textwidth]{x52527.png}
\caption{\texorpdfstring{Monotonicity of the potential function \(x=Q/R\) for initial \(n=52527=(26263,1)\)}{Monotonicity of the potential function \(x=Q/R\) for initial \(n=52527=(26263,1)\)}}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.65\textwidth]{x837799.png}
\caption{\texorpdfstring{Monotonicity of the potential function \(x=Q/R\) for initial \(n=837799=(418899,1)\)}{Monotonicity of the potential function \(x=Q/R\) for initial \(n=837799=(418899,1)\)}}
\end{figure}


\begin{thebibliography}{99}


\bibitem{yu2019survey} Yu F, Li L, Tang Q, et al. A survey on true random number generators based on chaos[J]. Discrete Dynamics in Nature and Society, 2019, 2019: 2545123.


\bibitem{lagarias1985} J. C. Lagarias, The 3x + 1 problem and its generalizations, \textit{The American Mathematical Monthly}, 92 (1985), 3--23.

\bibitem{Terras1976}
R. Terras,
\newblock A stopping time problem on the positive integers,
\newblock \emph{Acta Arithmetica}, vol. 30, pp. 241--252, 1976.



\bibitem{Tao2022}
T. Tao,
\newblock Almost all orbits of the Collatz map attain almost bounded values,
\newblock \emph{Forum of Mathematics, Pi}, vol. 10, e12, 2022.
\newblock (arXiv:1909.03562, 2019.)

\bibitem{ren2023partition}
W. Ren, Collatz Dynamics is Partitioned by Residue Class Regularly, \textit{Researches in Mathematics}, vol. 10, no. 1, 2023.


\bibitem{Steiner1977}
R. P. Steiner,
\newblock A theorem on the Syracuse problem,
\newblock \emph{Proceedings of the 7th Manitoba Conference on Numerical Mathematics}, pp. 553--559, 1977.

\bibitem{Simons2005}
J. L. Simons and B. M. M. de Weger,
\newblock Theoretical and computational bounds for \(m\)-cycles of the \(3n+1\) problem,
\newblock \emph{Acta Arithmetica}, vol. 117, no. 1, pp. 51--70, 2005.

\bibitem{lagarias2012} J. C. Lagarias, The 3x+1 problem: An annotated bibliography, II (2000--2009), arXiv:math/0608208, 2012.

\bibitem{ren2025reduced}
W. Ren, Reduced Collatz Dynamics is Periodical and the Period Equals 2 to the Power of the Count of $x/2$,
{\em Researches in Mathematics}, vol.~12, no.~1, 2025,
doi:10.1080/27684830.2025.2525611.

\bibitem{ren2019reduceddata}
W. Ren, Reduced Collatz Dynamics Data Reveals Properties for the Future Proof of Collatz Conjecture,
{\em Data}, vol.~4, no.~2, p.~89, 2019,
doi:10.3390/data4020089.


\bibitem{Abbott2015}
S. Abbott,
\newblock Understanding Analysis,
\newblock Springer, New York, 2nd edition, 2015.



\bibitem{Brualdi2010}
R.~A. Brualdi,
\newblock Introductory Combinatorics,
\newblock \emph{5th edition}, Pearson Education, Upper Saddle River, NJ, 2010.


\bibitem{barina2021convergence} D.~Bařina, Convergence verification of the Collatz problem, \emph{The Journal of Supercomputing}, 77(3):2681--2688, 2021.


\end{thebibliography}
\end{document}